\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=148mm,textheight=224mm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbf P}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Alb}{\operatorname{Alb}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\qc}{q_{\mathrm{coh}}}
\newcommand{\qa}{q_{\mathrm{Alb}}}

\title[On Debarre's inequality in positive characteristic]{On Debarre's inequality in positive characteristic}
\hypersetup{pdftitle={On Debarre's inequality  in positive characteristic}}
\date{}
\expandafter\providecommand\csname subjclassname@2020\endcsname
  {\textup{2020} Mathematics Subject Classification}
\begin{document}

\begin{abstract}
Let \(X\) be a smooth minimal projective surface of general type over
an algebraically closed field of positive characteristic with a non-trivial Albanese map. We prove
\(K_X^2\geq 2p_g(X)\) if the Albanese image of \(X\) is a surface,
or if it is a curve and \(\Pic^0_{X/k}\) is reduced. 
on the other hand,  we construct a fibred surface with elliptic Albanese
base, nonreduced Picard scheme, \(K_X^2=3\), and \(p_g(X)=2\), violating Debarre's inequality.
\end{abstract}
\maketitle

\section{Introduction}
Let \(k\) be an algebraically closed field, and let \(X\) be a smooth
connected minimal projective surface of general type over \(k\). We write
\(a_X:X\to\Alb(X)\) for its Albanese morphism and
\(p_g(X)=h^0(X,\omega_X)\) for its geometric genus. For \(k=\mathbf C\),
Debarre proved that \(K_X^2\geq 2p_g(X)\) whenever \(X\) is irregular
\cite[Th\'eor\`eme~6.1]{Debarre}, \cite{DebarreAdd}. In positive
characteristic the two integers \(h^1(X,\OO_X)\) and \(\dim\Alb(X)\)
can differ. Moreover, \(a_X\) can be inseparable even when its image
has dimension two.

\begin{theorem}\label{thm:main}
Assume that \(\operatorname{char}k>0\). If \(\dim a_X(X)=2\), then
\[
                         K_X^2\geq 2p_g(X).
\]
\end{theorem}

Equality occurs over every \(k\). For the product of two smooth curves
of genus two the Albanese image has dimension two, \(K_X^2=8\), and
\(p_g(X)=4\).

\begin{theorem}\label{thm:pencils}
Assume that \(\operatorname{char}k>0\) and that \(\dim a_X(X)=1\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(\Pic^0_{X/k}\) is reduced, then \(K_X^2\geq2p_g(X)\).
\item Over \(k=\overline{\mathbf F}_2\) there exists such a surface
with nonreduced \(\Pic^0_{X/k}\) whose Albanese variety is an elliptic
curve and whose invariants satisfy
\[
 K_X^2=3,\qquad p_g(X)=h^1(X,\OO_X)=2 .
\]
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:finite-char}
There is an integer \(p_0\), independent of \(X\), such that
\(K_X^2\geq2p_g(X)\) for every surface as above with
\(\dim a_X(X)=1\) in characteristic \(p\geq p_0\).
In every positive characteristic, any counterexample with
one-dimensional Albanese image satisfies \(p_g(X)\leq4\) and
\(K_X^2\leq7\). If \(p\) is odd, the stronger bounds
\(p_g(X)\leq3\) and \(K_X^2\leq5\) hold.
\end{corollary}

We outline the proof of Theorem~\ref{thm:main}. The Severi inequality
of Yuan and Zhang \cite{YZ} gives \(K_X^2\geq4\chi(\OO_X)\). It
implies the assertion as soon as \(p_g(X)\geq2h^1(X,\OO_X)-2\).
Section~\ref{sec:reduction} treats the canonical pencil, including a
genus-two pencil over \(\PP^1\), and then uses the degree-two part of the
homogeneous coordinate ring of the canonical image. The only numerical
case left is
\[
       \bigl(p_g(X),h^1(X,\OO_X),\chi(\OO_X),K_X^2\bigr)=(3,3,1,5).
\]
In this case the canonical image is \(\PP^2\) and multiplication
identifies \(\Sym^2 H^0(X,K_X)\) with \(H^0(X,2K_X)\). For a general
\(P\in(\Pic^0_{X/k})_{\red}\), the product of sections of \(K_X+P\) and
\(K_X-P\) thus gives a plane conic. Sections~\ref{sec:net}
and~\ref{sec:para} show that the canonical map has degree four and
that the divisor associated with \(K_X+P\) selects two of its sheets
over a general point of the conic. Their sum in \(\Alb(X)\) is
constant as both the point and \(P\) vary. In
Sections~\ref{sec:pair} and~\ref{sec:monodromy} we use this
constancy to rule out the possible monodromy actions on the pairs.

For Theorem~\ref{thm:pencils}\textup{(i)}, finite \'etale covers of
the base of the Albanese pencil give a lower bound for \(K_X^2\)
in terms of \(p_g(X)\) and \(R^1 f_*\OO_X\)
(Section~\ref{sec:pencils}). For \textup{(ii)}, we construct a
purely inseparable double cover of a ruled surface over a supersingular
elliptic curve. Its generic fibre is obtained by base change from the
family of Simarra Ca\~nate and St\"ohr \cite{SS}. We compute the
invariants of the minimal surface by resolving this cover and
contracting one curve (Section~\ref{ex:section}).

For Corollary~\ref{cor:finite-char}, we show that every counterexample
with one-dimensional Albanese image has \(p_g(X)\leq4\) and
\(K_X^2\leq7\), including in characteristic two. In fibre genera
three and four the argument uses nef classes arising from
subbundles of the canonical pushforward on an elliptic curve.
In odd characteristic we also exclude \(p_g(X)=4\)
(Proposition~\ref{prop:pg4-odd}). A ramification argument handles
the separable map from the generic canonical fibre to the Albanese
base; in the inseparable case we use a pulled-back differential.
The resulting bound \(K_X^2\leq5\) in odd characteristic allows us
to apply Liedtke's theorem on reducedness of the Picard scheme
for just five values of \(K_X^2\)
\cite[Theorem~3.3]{LiePic}.

\smallskip\noindent
\textit{Notation.}
Throughout the paper \(k\) is algebraically closed of characteristic
\(p>0\). We abbreviate \(p_g(X)\) to \(p_g\) and write
\[
 \qc=h^1(X,\OO_X),\qquad
 \qa=\dim\Alb(X),\qquad \chi=\chi(\OO_X)=1-\qc+p_g .
\]
In the proof of Theorem~\ref{thm:main}, \(A=\Alb(X)\) and
\(B=(\Pic^0_{X/k})_{\red}=A^\vee\). In particular
\(\dim B=\qa\leq\qc\). We use additive notation for line bundles.
A fibration \(f:X\to C\) has connected fibres and \(f_*\OO_X=\OO_C\).
The genus of a fibre means its arithmetic genus.

\section{Preliminary facts}\label{sec:prelim}
We first record the numerical estimates used in the proof of
Theorem~\ref{thm:main}.

\begin{lemma}\label{lem:basic}
Let \(X\) satisfy the hypotheses of Theorem~\ref{thm:main}. Then
\[
 \chi\geq1,\qquad K_X^2\geq4\chi,\qquad
 H^1(X,2K_X)=0,\qquad h^0(X,2K_X)=K_X^2+\chi.
\]
There are only finitely many integral rational curves on \(X\) and on
any fixed smooth surface obtained from \(X\) by point blowups.
\end{lemma}
\begin{proof}
Gu--Sun--Zhou give \(K_X^2\leq32\chi\) \cite[Theorem~1.5]{GSZ}.
Since \(K_X^2>0\), this gives \(\chi\geq1\). The second assertion
is the Severi inequality of Yuan--Zhang \cite{YZ}.

Ekedahl's vanishing theorem \cite[Main theorem (i)]{Eke88} gives
\(H^1(X,-K_X)=0\) except possibly in characteristic two, for surfaces
birational to purely inseparable double covers of rational or K3
surfaces. Each such cover is dominated rationally by a Frobenius
twist of the surface it covers. A rational map from that twist to an
abelian variety extends to a morphism and is constant, since the
Albanese variety of a rational or K3 surface is trivial. Thus the
exceptional case cannot occur here. Serre duality gives the asserted
vanishing, and Riemann--Roch gives the formula for \(h^0(2K_X)\),
since \(H^0(X,-K_X)=0\).

Every rational curve is contracted by the Albanese morphism. The
birational part of the Stein factorization of this generically finite
morphism has only finitely many exceptional curves. The same argument
applies to its composition with any fixed sequence of point blowups.
\end{proof}

We use three standard facts about abelian varieties. A rational map
from a smooth variety to an abelian variety extends to a morphism.
A morphism between abelian varieties is a translate of a homomorphism.
Finally, an abelian subvariety of a constant abelian variety over an
extension of the algebraically closed field \(k\) descends to \(k\).
We use these facts also after extending the ground field; see \cite{Milne}.

\begin{lemma}\label{lem:null}
Let \(g:Y\to\PP^2\) be a dominant generically finite morphism from a
smooth projective surface and set \(H=g^*\OO_{\PP^2}(1)\).
There are finitely many prime curves \(C\) with \(H\cdot C=0\), and
their intersection matrix is negative definite. In particular, a
numerically trivial divisor supported on these curves is zero.
\end{lemma}
\begin{proof}
Write \(Y\xrightarrow{\rho}S\xrightarrow{\nu}\PP^2\) for the Stein
factorization. The surface \(S\) is normal, \(\rho\) is birational, and
\(\nu\) is finite. Since \(\nu^*\OO_{\PP^2}(1)\) is ample, the curves
in question are precisely the exceptional curves of \(\rho\). The
negative definiteness theorem for exceptional curves gives both
assertions.
\end{proof}

\begin{lemma}\label{lem:moving}
Let \(X\) be a smooth projective surface. The general members of a
nonconstant algebraic family of integral curves \(G_t\) with
\(G_t^2=0\) are fibres of a morphism from \(X\) to a smooth projective
curve.
\end{lemma}
\begin{proof}
Take an integral parameter curve in the reduced Hilbert scheme. Its
members are algebraically equivalent, so distinct general members have
intersection number zero and are disjoint. At a general member \(G\),
the Hilbert tangent space is \(H^0(G,\OO_G(G))\) and has dimension
at least one. A degree-zero line bundle on the integral curve \(G\)
with a nonzero section is trivial. The Hilbert scheme is consequently
smooth of dimension one at \(G\).

The evaluation map from the universal curve dominates \(X\), and a
general point lies on a unique member. At a smooth point of \(G\) the
tangent to the parameter has nonzero normal component, since the
corresponding normal section is nowhere zero. Evaluation is therefore
generically separable and birational. The induced rational map to the
smooth completion of the parameter curve has no base point: such a
point would belong to two distinct general members. Stein
factorization gives the asserted fibration.
\end{proof}

\section{Genus-two fibrations and the numerical reduction}\label{sec:reduction}

\begin{lemma}\label{lem:g2p1}
If \(X\) is as in Theorem~\ref{thm:main} and admits a fibration
\(f:X\to\PP^1\) of fibre arithmetic genus two, then \(K_X^2\ge2p_g(X)\).
\end{lemma}
\begin{proof}
Put \(K=k(\PP^1)\) and \(A=\Alb(X)\). The generic fibre of \(f\) is
regular and geometrically integral. Let \(C\) be the normalization
of the geometric generic fibre. The map \(C\to A_{\overline K}\) is
nonconstant, since otherwise the Albanese morphism would factor
rationally through \(\PP^1\) and hence be constant. In particular,
\(C\) cannot have genus zero. If \(C\) had genus one, its image would
be a translate of an elliptic subvariety \(E_{\overline K}\subset A_{\overline K}\).
By rigidity, this subvariety descends to \(E\subset A\) over \(k\).
The induced map to \(A/E\) would factor rationally through \(\PP^1\)
and be constant, so the Albanese image would have dimension at
most one. It follows that \(C\) has genus two. This equals the
arithmetic genus of the fibre, so the geometric generic fibre is smooth.

Let \(J\) be the Jacobian of the generic fibre over \(K\).
Restriction of the Albanese morphism induces \(J\to A_K\).
Its image is a constant abelian subvariety \(A'_K\).
The map \(X\to A/A'\) is constant on the generic fibre, hence factors
rationally through \(\PP^1\) and is constant. Since the Albanese image
generates \(A\), we have \(A'=A\). Consequently \(\dim A=2\) and
\(J\to A_K\) is an isogeny.

For \(\ell\ne p\) the isogeny identifies the rational \(\ell\)-adic
Tate module of \(J\) with that of \(A_K\). It is therefore unramified
at every point of \(\PP^1\), and \(J\) has everywhere good reduction.
By the criterion of Deligne and Mumford \cite[Theorem~2.4]{DM}, the
generic fibre has a stable model over \(\PP^1\). Its fibres are of
compact type.

This stable family is not isotrivial. In an isotrivial stable
family, separatedness of the moduli space of stable curves forces
every fibre to have the same isomorphism class as the geometric
generic fibre. If that fibre is smooth, the isomorphism torsor
therefore makes the family constant over a finite \'etale cover,
using finiteness and unramifiedness of its automorphism scheme.
There is no nontrivial connected finite \'etale cover of \(\PP^1\).
An isotrivial family here would make \(X\) birational to a product
of a curve with \(\PP^1\), contradicting general type.

We apply Ekedahl's argument \cite[III, proof of Proposition~2.1,
pp.~176--177]{Eke87}. The isogeny with a constant abelian surface
extends over the base. Its dual expresses the relative Jacobian as
a quotient of a constant abelian surface by a family of subgroup
schemes of fixed order. A nonsupersingular abelian surface
has only finitely many such subgroup schemes. Constancy of the
quotient, followed by rigidity of polarizations and Torelli, would
make the curve family isotrivial. The Jacobians are therefore
supersingular.

Ekedahl's classification
\cite[III, Theorem~1.1, pp.~173--176]{Eke87} identifies the stable
family, after a finite \'etale cover of the base, with a pullback of a
Moret--Bailly family. Since \(\PP^1\) has no nontrivial connected
finite \'etale cover, the pullback is along a nonconstant map
\(h:\PP^1\to\PP^1\). Write \(n=\deg h\), including its inseparable degree.

For a stable family of compact type, the Hodge bundle is the dual
of the Lie bundle of its relative Jacobian. The Moret--Bailly
Jacobian has Lie bundle \(\OO(1)\oplus\OO(-p)\) by
\cite[Proposition 3.2]{RS}, specialized to base dimension one and
degree one. Formation of the Hodge bundle commutes with base change.
Thus the Hodge bundle of the pullback is
\(\OO(np)\oplus\OO(-n)\). After tensoring with \(\omega_{\PP^1}\),
its global sections are the canonical sections of the total surface,
a space of dimension \(np-1\). The Hodge bundle has degree \(n(p-1)\),
so the Euler characteristic of the total surface is \(n(p-1)-1\).
These invariants agree with those of the regular resolution of the
stable model and hence with those of \(X\). We obtain
\begin{equation}\label{eq:mbhodge}
 p_g=np-1,\qquad \chi(\OO_X)=n(p-1)-1.
\end{equation}
The original Moret--Bailly curve family has smooth total space and
\(5(p-1)\) singular fibres, each consisting of two elliptic curves
meeting in one ordinary node. Katsura and Oort give this description
in odd characteristic \cite[Section~1, (1.13)]{KO}. In characteristic
two, it follows from Moret--Bailly's construction \cite[p.~A789]{MB79}.
See also \cite[p.~177]{Eke87}.
After degree-\(n\) base change, the total number of nodes, counted
with their thicknesses, is \(5n(p-1)\). Resolving a local equation
\(uv=t^e\) is crepant and yields \(e\) nodes in the semistable fibre.
Thus, for the regular resolution \(Z\), the relative Noether formula
gives
\[
 K_{Z/\PP^1}^2=12n(p-1)-5n(p-1)=7n(p-1),
 \qquad K_Z^2=7n(p-1)-8.
\]
The minimal model is \(X\), so \(K_X^2\ge K_Z^2\) and
\[
 K_X^2-2p_g(X)\ge n(5p-7)-6.
\]
The right-hand side is positive for \(p\ge3\). If \(p=2\),
Lemma~\ref{lem:basic} and \eqref{eq:mbhodge} give \(n-1=\chi\ge1\),
so \(3n-6\ge0\).
\end{proof}

\begin{proposition}\label{prop:pencil}
A counterexample to Theorem~\ref{thm:main} has two-dimensional
canonical image.
\end{proposition}
\begin{proof}
Assume \(K_X^2<2p_g\) and abbreviate \(K=K_X\).
Lemma~\ref{lem:basic} gives \(p_g\ge3\). The canonical image is
nondegenerate and cannot be a point. Suppose it is a curve.
Write \(|K|=F+|M|\), with \(F\) fixed, resolve the moving pencil,
and take its Stein factorization over a smooth curve \(C\).

If \(b=g(C)\ge1\), every exceptional rational curve maps to a point
of \(C\), so the fibration descends to \(X\). We have \(M=f^*D\) with
\(h^0(C,D)=p_g\). Write \(a=\deg D\), and let \(G\) be a general fibre.
Since \(G^2=0\), nefness, the Hodge index theorem and adjunction give
\(K\cdot G\ge2\). If \(D\) is special, Clifford's theorem gives
\(a\ge2(p_g-1)\ge p_g\). Otherwise Riemann--Roch gives \(a=p_g+b-1\ge p_g\).
It follows that \(K^2\ge K\cdot M=aK\cdot G\ge2p_g\), a contradiction.

If \(C=\PP^1\), let \(G\subset X\) be the image of a general fibre of
the resolved pencil. Then \(G^2\ge0\),
\(M\equiv(p_g-1)G\), and
\[
 K^2\ge(p_g-1)K\cdot G.
\]
Since \(p_g\ge3\), strict failure of the desired inequality forces
\(K\cdot G\le2\). Hodge index excludes zero. If \(K\cdot G=1\),
then \(0\le G^2\le1/K^2<1\), and \(G^2=0\) contradicts adjunction
parity. Hence \(K\cdot G=2\). Now
\(0\le G^2\le4/K^2\le1\), and parity gives \(G^2=0\).
The fibre pencil has no base points on \(X\), and adjunction gives
\(p_a(G)=2\). Lemma~\ref{lem:g2p1} is the required contradiction.
\end{proof}

\begin{lemma}\label{lem:hilbert}
For an integral nondegenerate surface \(\Sigma\subset\PP^r\),
its quadratic Hilbert function satisfies \(h_\Sigma(2)\ge3r\).
\end{lemma}
\begin{proof}
For \(r=2\) this is immediate. Otherwise a general hyperplane section
is an integral nondegenerate curve \(C\subset\PP^{r-1}\).
A further general hyperplane section is a finite scheme \(\Gamma\)
spanning \(\PP^{r-2}\). The Hilbert function of a finite projective
scheme is nondecreasing, so \(h_\Gamma(2)\ge h_\Gamma(1)=r-1\).
Taking first differences in the homogeneous coordinate rings,
and allowing saturation of the hyperplane-section ideals, gives
\[
 h_C(2)\ge h_C(1)+h_\Gamma(2)\ge r+(r-1),
 \quad
 h_\Sigma(2)\ge h_\Sigma(1)+h_C(2)\ge(r+1)+(2r-1).
\]
\end{proof}

\begin{proposition}\label{prop:row}
Every counterexample has
\begin{equation}\label{eq:row}
 (p_g,\qc,\chi(\OO_X),K_X^2)=(3,3,1,5),
 \qquad \qa\in\{2,3\}.
\end{equation}
\end{proposition}
\begin{proof}
The canonical image is a nondegenerate integral surface
\(\Sigma\subset\PP^{p_g-1}\). Its quadratic coordinate functions
inject into \(H^0(X,2K_X)\), so Lemmas~\ref{lem:basic} and
\ref{lem:hilbert} give
\[
 K_X^2+\chi(\OO_X)\ge3p_g-3,\qquad
 K_X^2\ge2p_g+\qc-4.
\]
Together with \(K_X^2\le2p_g-1\), this gives \(2\le\qc\le3\).
Severi yields
\[
 4(p_g-\qc+1)\le2p_g-1,\qquad 2p_g\le4\qc-5.
\]
Since \(p_g\ge3\), we get \(\qc=3\) and \(p_g=3\).
Thus \(\chi=1\), and the preceding inequalities give \(K_X^2=5\).
\end{proof}

\begin{lemma}\label{lem:nog2}
Under \eqref{eq:row}, maximal Albanese dimension and a
two-dimensional canonical image, \(X\) admits no genus-two fibration.
\end{lemma}
\begin{proof}
Suppose \(f:X\to C\) is such a fibration, and put \(b=g(C)\).
If a fibre is \(mD\) for a divisor \(D\) with integer coefficients, then
\(D^2=0\) and \(K_X\cdot D=2/m\). Thus \(m\mid2\), and adjunction parity
excludes \(m=2\). The component multiplicities of every fibre therefore
have greatest common divisor one. Raynaud's criterion
\cite[Theorems~7.2.1 and~8.2.1]{Raynaud} gives cohomological
flatness, from which relative duality and Riemann--Roch give
\begin{equation}\label{eq:hodge}
 \deg f_*\omega_{X/C}=\chi(\OO_X)-(b-1)=2-b.
\end{equation}

If \(b=0\), Lemma~\ref{lem:g2p1} contradicts \(5<2p_g=6\).
If \(b=1\), the rank-two bundle \(\mathcal E=f_*\omega_X\) has degree
one and three independent global sections. Its determinant has
a one-dimensional space of global sections. If three independent
sections \(s_1,s_2,s_3\) had generic rank two, we could assume
\(s_1\wedge s_2\ne0\). Both \(s_1\wedge s_3\) and \(s_2\wedge s_3\) would
then be constant multiples of \(s_1\wedge s_2\), giving a constant
linear relation among the three sections. Thus they have generic rank one. Ratios of the canonical
sections belong to \(k(C)\), so the canonical map is composed with
the fibration, a contradiction.

Finally, if \(b\ge2\), a general fibre is an integral Cartier
divisor on \(X\), hence is \(2\)-connected. Its dualizing system is
base-point free by \cite[Section 0, Proposition 1.2]{Eke88}.
It has dimension one and degree two, so gives a finite flat
double cover of \(\PP^1\).
The fibration is hyperelliptic, including when its general fibre
is singular. The slope inequality in \cite[Theorem 1.1(a)]{GSZ}
and \eqref{eq:hodge} give
\[
 K_X^2=K_{X/C}^2+8(b-1)
 \ge2(2-b)+8(b-1)=2+6(b-1)\ge8.
\]
This contradicts \(K_X^2=5\).
\end{proof}

\section{The canonical map and reducible inverse images of lines}\label{sec:net}

Assume henceforth that $X$ is a counterexample to Theorem~\ref{thm:main}.
By Propositions~\ref{prop:pencil} and \ref{prop:row}, the canonical system
is a net and its image is $\PP^2$. Resolve its base ideal by blowing up
the successive base points, and write
\begin{equation}\label{eq:can}
 \pi^*|K_X|=G+|H|,\qquad g:Y\to\PP^2,\qquad
 H=g^*\OO_{\PP^2}(1),\qquad d=H^2=\deg g .
\end{equation}
Here $\pi:Y\to X$ denotes the resolution, and $G$ is the fixed divisor
of the pulled-back net, including the contributions of infinitely near
base points. The degree $d$ is the degree of the function field extension.

\begin{lemma}\label{lem:degrees}
One has $2\le d\le5$. If $d\ge4$, the canonical system on $X$ has
no fixed divisor. For $d=5$ one has $Y=X$ and $H=K_X$. For $d=4$ the
canonical base scheme consists of a single reduced point $b$, and, writing
$E$ for the exceptional curve, one has
\begin{equation}\label{eq:quartic}
 Y=\operatorname{Bl}_bX,\qquad H=\pi^*K_X-E,\qquad H\cdot E=1 .
\end{equation}
\end{lemma}
\begin{proof}
Write $|K_X|=F+|M|$, where $F$ is fixed, and let $m_i$ be the
multiplicities of the successive base points of $|M|$. Since $M$
and $K_X$ are nef,
\[
 d=M^2-\sum_i m_i^2\le M^2\le K_X\cdot M\le K_X^2=5 .
\]
If $d=1$, the canonical map is birational onto $\PP^2$, contrary to
the assumption that $X$ is of general type.

Suppose $d\ge4$. The Hodge index theorem gives
$(K_X\cdot M)^2\ge5M^2\ge20$. Hence $K_X\cdot M=5$ and
$K_X\cdot F=0$. As $F^2=M^2-5$ and $4\le M^2\le5$, adjunction
parity gives $F^2=0$. The Hodge index theorem then gives $F\equiv0$,
and effectivity gives $F=0$.

It follows that $\sum_i m_i^2=5-d$. If $d=5$ there are no base
points. If $d=4$ there is one point $b$ of multiplicity one, with no
infinitely near base point. The linear terms of the sections at $b$
have no common zero on the exceptional $\PP^1$, so they span
$\mathfrak m_b/\mathfrak m_b^2$. By Nakayama's lemma the base ideal
at $b$ is $\mathfrak m_b$. This proves \eqref{eq:quartic}.
\end{proof}

\begin{proposition}\label{prop:bad}
Let $Y\to S\xrightarrow{\nu}\PP^2$ be the Stein factorization of $g$.
There are only finitely many lines $L\subset\PP^2$ for which $\nu^*L$
is nonintegral.
\end{proposition}
\begin{proof}
The normal surface $S$ is Cohen--Macaulay, and $\PP^2$ is regular,
so $\nu$ is finite flat. Pulling back the universal line along $\nu$
gives a proper flat family over the dual plane. Its locus of
geometrically integral fibres is open. If the complement were
infinite, it would contain an integral curve. After a finite extension
of the function field of this curve and restriction to a dense open
of its normalization in that extension, the geometric prime components
of the generic line pullback, and their strict transforms on $Y$,
spread out in families.

For a line $L$ in this family, $\nu^*L$ has no embedded points, since
it is a Cartier divisor on a Cohen--Macaulay surface. The degrees of
its prime components over $L$, counted with multiplicity, sum to $d$.
A component of degree one has rational strict transform on $Y$.
By Lemma~\ref{lem:basic} there are only finitely many such curves, and
each maps onto just one line. We may therefore assume that all the
component degrees are at least two. This excludes $d=2,3$ because the
pullback is nonintegral.

If $d=5$, the degrees must be two and three, each with multiplicity
one. By Lemma~\ref{lem:degrees}, $Y=X$ and $H=K_X$. The strict
transforms of the degree-two components thus give a moving family
$G_t$ on $X$ with $K_X\cdot G_t=2$.

If $d=4$, there are two degree-two components counted with
multiplicity, possibly equal. Use \eqref{eq:quartic} and omit the
line $g(E)$. Then $E$ is not a component of $g^*L$, and its
intersection with every component is nonnegative. Since
$E\cdot g^*L=1$, at least one of the two degree-two components
has strict transform $C_t$ disjoint from $E$. The same count applies
when the component occurs twice or $g^*L$ contains contracted curves.
Choosing such a component over the generic parameter gives a moving
family $G_t=\pi_*C_t$ on $X$, with
\[
 K_X\cdot G_t=(H+E)\cdot C_t=2 .
\]
In both cases the members $G_t$ move because their images under the
canonical map are distinct lines. Distinct general members are
algebraically equivalent, so their intersection is nonnegative.
The Hodge index theorem gives
\[
 0\le G_t^2\le \frac{(K_X\cdot G_t)^2}{K_X^2}=\frac45 .
\]
Thus $G_t^2=0$. By Lemma~\ref{lem:moving} these curves are general
fibres of a fibration, and adjunction gives $p_a(G_t)=2$. This
contradicts Lemma~\ref{lem:nog2}.
\end{proof}

\section{Paracanonical divisors and plane conics}\label{sec:para}

\begin{proposition}\label{prop:para}
There is a dense open subset $U\subset B\setminus\{0\}$ stable under
$P\mapsto-P$ such that $h^0(Y,H+\pi^*P)=1$ for every geometric
point $P$ of $U$. The unique effective divisor $D_P$ in
$|H+\pi^*P|$ varies algebraically with $P$. There is a quasi-finite
morphism $\mu:U\to\PP H^0(\PP^2,\OO(2))$ such that
\begin{equation}\label{eq:conics}
 D_P+D_{-P}=g^*Q_P,\qquad Q_P=\mu(P).
\end{equation}
\end{proposition}
\begin{proof}
The multiplication map
\begin{equation}\label{eq:sym}
 \Sym^2 H^0(X,K_X)\xrightarrow{\ \sim\ }H^0(X,2K_X)
\end{equation}
is injective because the canonical image is $\PP^2$.
Both spaces have dimension six by \eqref{eq:row} and
Lemma~\ref{lem:basic}. Thus the pullback of every bicanonical
section vanishes along $2G$.

Let $0\ne P\in B$. A nontrivial numerically trivial bundle has no
nonzero section, since a nonzero effective divisor has positive
intersection with an ample divisor. Serre duality and Riemann--Roch
give
\[
 h^2(X,K_X+P)=0,\qquad h^0(X,K_X+P)=1+h^1(X,K_X+P)\ge1 .
\]
Fix a normalized Poincar\'e bundle on $X\times B$. For each prime
component $\Gamma$ of $G$, let $\alpha_\Gamma$ be the minimum order
of vanishing along $\Gamma$ of a nonzero section of $\pi^*(K_X+P)$
at the generic parameter $P$. This minimum is constant on a dense
open subset of $B$. Indeed, by cohomology and base change we may
make the dimensions of the spaces of sections of the twists by
$-j\Gamma$ constant for $0\le j\le\alpha_\Gamma+1$. Intersect these
opens for all $\Gamma$ with their images under inversion. The minimum
is then $\alpha_\Gamma$ for both $P$ and $-P$. Choose sections
attaining it for the two parameters. Their product is bicanonical,
so \eqref{eq:sym} gives
\[
 2\alpha_\Gamma\ge2\operatorname{coeff}_\Gamma(G).
\]
Consequently division by the canonical section of $G$ identifies
\[
 H^0(X,K_X+P)\simeq H^0(Y,H+\pi^*P)
\]
throughout this open. Moreover the injections
\[
 H^0(\PP^2,\OO(2))\hookrightarrow H^0(Y,2H)
 \hookrightarrow H^0(X,2K_X)
\]
are isomorphisms, since the outer spaces have dimension six.

After shrinking the open $U$ again, preserving inversion, the spaces
$H^0(Y,H+\pi^*P)$ form a vector bundle $\mathcal E$ of rank $m\ge1$
whose formation commutes with field extension. Put $\iota(P)=-P$
and let projective bundles parametrize lines of sections.
Multiplication gives a morphism
\[
 \Phi:\PP_U(\mathcal E)\times_U\PP_U(\iota^*\mathcal E)
 \longrightarrow \PP H^0(\PP^2,\OO(2)).
\]
It is defined at every point since a product of nonzero sections
on the integral surface $Y$ is nonzero.

Fix a geometric conic $Q$. A pair above $Q$ determines an effective
subdivisor $D$ of $g^*Q$, and there are only finitely many choices
of $D$. Each determines $\pi^*P=\OO_Y(D-H)$, hence $P$, since
pullback by $\pi$ is injective on Picard groups after every field
extension. The two divisors $D$ and $g^*Q-D$ determine their
respective sections up to scalar. Thus $\Phi$ is quasi-finite and
\[
 \dim B+2m-2\le5 .
\]
Since $\dim B\ge2$, it follows that $m=1$ or $2$.

Suppose $m=2$. Fix $P\in U$, a nonzero section $s$ of $H+\pi^*P$,
and a basis $t_0,t_1$ of $H^0(Y,H-\pi^*P)$. The products $st_0,st_1$
give independent conics. As $H\cdot D_s=d>0$ for
$D_s=\operatorname{div}(s)$, the image of each $H$-positive component
of $D_s$ is a common curve of the two conics. Their common curve is a
line $L$ since two independent quadrics cannot have a common factor
of degree two. Write the conics of the pencil as $L+M_t$. For a
residual line $M_t\ne L$ one has
\[
 D_s+\operatorname{div}(t)=g^*(L+M_t).
\]
Every $H$-positive component of $D_s$ maps onto $L$ and hence has
coefficient zero in $g^*M_t$. Its coefficient in $D_s$ is therefore
at most its coefficient in $g^*L$. Since $H\cdot D_s=H\cdot g^*L=d$,
the two divisors agree on all $H$-positive primes. Their difference
is supported on $H$-null primes and is numerically trivial, being
linearly equivalent to $\pi^*P$. Lemma~\ref{lem:null} gives
$D_s=g^*L$, whence $P=0$, contrary to the choice of $U$.

We conclude that $m=1$. The relative evaluation map defines an
effective relative Cartier divisor $\mathcal D$ on $Y\times U$ with
fibres $D_P$. Both projective bundles in the source of $\Phi$ now
identify with $U$, giving the asserted morphism $\mu$. The
multiplication of the two evaluation sections gives \eqref{eq:conics}
as an equality of relative Cartier divisors. In particular
$Q_{-P}=Q_P$.
\end{proof}

\begin{proposition}\label{prop:quartic}
After shrinking $U$, every $Q_P$ is a smooth conic. The canonical
map has degree $d=4$ and satisfies \eqref{eq:quartic}. Each $D_P$
has a unique $H$-positive prime component $C_P$. It has multiplicity
one and maps separably to $Q_P$ with degree two. Moreover,
$C_P\ne C_{-P}$ and $g$ is generically separable.
\end{proposition}
\begin{proof}
Call a line $L$ good if $\nu^*L$ is integral. Then $g^*L$ has a
unique $H$-positive prime component, of multiplicity one and
$H$-degree $d$. Suppose $Q_P=L+L'$ with $L$ good and $L'\ne L$.
The component over $L$ occurs in exactly one of $D_P,D_{-P}$ and
accounts for its entire $H$-degree. If $Q_P=2L$ with $L$ good,
the same component occurs with multiplicity one in each divisor,
since each has $H$-degree $d$. In either case one of the divisors
differs from $g^*L$ by a numerically trivial divisor supported on
$H$-null curves. By Lemma~\ref{lem:null} the two divisors coincide,
which would give $P=0$.

Thus every line factor of a singular geometric $Q_P$ is bad.
Proposition~\ref{prop:bad} leaves only finitely many such conics.
Since $\mu$ is quasi-finite, we may remove their inverse images
from $U$. All remaining conics are smooth, including in
characteristic two.

For each $H$-positive prime $C$ of $D_P$ the projection formula gives
\[
 H\cdot C=2\deg(C\to Q_P).
\]
Hence $d=H\cdot D_P$ is even. If $d=2$, each $Q_P$ would be the
image of a curve mapping birationally onto it. This would give
infinitely many rational curves on $Y$, since $\mu$ is quasi-finite
and $\dim U\ge2$, contrary to Lemma~\ref{lem:basic}. Thus $d=4$
by Lemma~\ref{lem:degrees}, and \eqref{eq:quartic} follows.

Remove also the parameters for which $Q_P$ is the image of a
rational curve on $Y$. There are finitely many by Lemma~\ref{lem:basic}
and quasi-finiteness. Every $H$-positive prime of $D_P$ now has
degree at least two over $Q_P$. The total $H$-degree four leaves
exactly one such prime $C_P$, with multiplicity one and degree two.
After removing $B[2]$, we have $C_P\ne C_{-P}$. Indeed, equality
would make $D_P-D_{-P}$ numerically trivial and supported on
$H$-null primes. Lemma~\ref{lem:null} would give $D_P=D_{-P}$,
hence $2P=0$. By \eqref{eq:conics} the coefficient of $C_P$ in
$g^*Q_P$ is therefore one.

The degree-two map $C_P\to Q_P$ is separable for $p\ne2$. In
characteristic two the only purely inseparable extension of degree
two of the rational function field $k(t)$ is $k(t^{1/2})$ over an
algebraically closed ground field. Such an extension would make
$C_P$ rational, a case already excluded. Thus the residue extension
at the prime of $S$ corresponding to $C_P$ is separable. Its
ramification index over $Q_P$ is one by the coefficient computation.
The local criterion for unramifiedness applied to these discrete
valuation rings shows that $\nu$ is unramified at this prime. As
$\nu$ is flat, it is \'etale there. Its \'etale locus is therefore
dense in $S$, so $g$ is generically separable.
\end{proof}

\section{Pairs of sheets and their Albanese sum}\label{sec:pair}

Let $A=\Alb(X)$ and $a=a_X\circ\pi:Y\to A$. By
Proposition~\ref{prop:quartic}, there is a dense open $S_0\subset\PP^2$
over which $V=g^{-1}(S_0)\to S_0$ is finite \'etale of degree four.
We take $S_0$ disjoint from the images of the $H$-null curves. Let
\[
 \mathcal Q=\{(z,P)\in\PP^2\times U:z\in Q_P\},\qquad
 q:\mathcal Q\to U,\qquad T=\mathcal Q\cap(S_0\times U).
\]
The morphism $q$ is obtained by pulling back the universal family of
smooth plane conics. It is smooth and surjective with geometrically
integral fibres. Since $U$ is smooth and integral, so is $\mathcal Q$.
The projection $\mathcal Q\to\PP^2$ is dominant. Indeed, a proper
closed subset of $\PP^2$ contains only finitely many integral conics,
whereas the quasi-finite morphism $\mu$ has positive-dimensional
image. Thus $T$ is a dense open of $\mathcal Q$ and dominates $S_0$.

\begin{lemma}\label{lem:selection}
There is an open-and-closed subscheme $Z\subset W=V\times_{S_0}T$
that is finite \'etale of degree two over $T$. Over a parameter
$P\in U$, its restriction to $Q_P\cap S_0$ is $C_P\cap V$.
The involution $(z,P)\mapsto(z,-P)$ exchanges $Z$ and its complement
in $W$.
\end{lemma}
\begin{proof}
Write $\iota(P)=-P$ and use the same notation for the induced
involution on $V\times U$. On this product, \eqref{eq:conics} is an
equality of effective Cartier divisors
\[
                 \mathcal D+\iota^*\mathcal D=W.
\]
Here $W$ is the pullback of $T$ along $V\times U\to S_0\times U$.
In particular, $W$ is \'etale over $T$ and hence regular. Its
irreducible components are disjoint, each of multiplicity one.
Consequently $\mathcal D|_{V\times U}$ is a union $Z$ of these
components, with their reduced structures, and $\iota^*\mathcal D$
is the complementary union. Thus $Z\to T$ is finite \'etale.
By Proposition~\ref{prop:quartic}, removing the $H$-null curves
leaves precisely $C_P\cap V$ in $D_P$. This curve has degree two
over $Q_P\cap S_0$ whenever the latter open is nonempty. Since $T$
is connected, $Z\to T$ has degree two everywhere.
\end{proof}

\begin{proposition}\label{prop:trace}
There is a point $c\in A(k)$ with the following property. For every
geometric point $(z,P)$ of $T$, if $y_1,y_2$ are the two points in
the fibre of $Z$, then
\begin{equation}\label{eq:constant}
                      a(y_1)+a(y_2)=c.
\end{equation}
\end{proposition}
\begin{proof}
After an \'etale base change splitting $Z\to T$, the two sections of
$Z$ give two morphisms to $A$. Their sum is symmetric and therefore
descends to a morphism $t:T\to A$. By the extension theorem for
rational maps from a smooth variety to an abelian variety
\cite{Milne}, $t$ extends to $\mathcal Q$. Every geometric fibre of
$q$ is isomorphic to $\PP^1$, so $t$ is constant on that fibre.
Its two pullbacks to $\mathcal Q\times_U\mathcal Q$ thus agree on
geometric points. The fibre product is smooth over $U$ and reduced,
so these pullbacks agree as morphisms. Faithfully flat descent along
$q$ gives $c_U:U\to A$ with $t=c_U\circ q$. Applying the extension
theorem once more gives a morphism $c_B:B\to A$. Hence
$c_B(P)=c_0+\varphi(P)$ for a point $c_0\in A(k)$ and a homomorphism
$\varphi:B\to A$.

To prove that $\varphi=0$, fix homogeneous coordinates on the space
of plane conics. On $B$, the six coordinates of the rational map
$\mu:B\dashrightarrow\PP^5$ can be written as sections
$s_0,\ldots,s_5$ of a line bundle $N$ with no common divisorial
zero. Indeed, one clears the poles of the coordinates and removes
their common fixed divisor. The linear system they span defines a
generically finite map onto its image, so $N$ is big. It is also
effective, hence nef on the abelian variety $B$. A big and nef
line bundle on an abelian variety is ample \cite{Milne}.

For $z\in\PP^2(k)$, let $s_z$ be the section of $N$ obtained by
evaluating the conic with coefficients $s_0,\ldots,s_5$ at $z$.
It is defined up to a nonzero scalar. We may choose $z\in S_0(k)$
such that $s_z\ne0$ and no component of its zero divisor $M_z$ lies
in $B\setminus U$. Indeed, the coefficients define a nonzero conic
over $k(B)$ and over the residue field of the generic point of each
boundary divisor. For each of these finitely many conics, the
constant points $z$ at which it vanishes lie in a proper closed subset
of $\PP^2$: expanding its coefficients in a $k$-basis of their span
gives a finite system of equations over $k$, at least one of which is
nonzero.

The divisor $M_z$ is nonempty since $N$ is ample and $\dim B\ge2$.
Each irreducible component $R$ of $M_z$ meets $U$ densely. Write
$g^{-1}(z)=\{y_1,y_2,y_3,y_4\}$. For $P\in R\cap U$ the conic
$Q_P$ contains $z$. It follows from the construction of $t$ that
\[
             c_B(P)\in\{a(y_i)+a(y_j):1\le i<j\le4\}.
\]
Since $R$ is irreducible, $c_B$ contracts $R$. Thus every component
of $M_z$ lies in a fibre of $\varphi$. If $\dim\varphi(B)\ge2$,
those fibres have dimension at most $\dim B-2$, which is impossible.
If $\dim\varphi(B)=1$, each $R$ is a translate of the reduced
identity component of $\ker\varphi$. This abelian subvariety has
dimension $\dim B-1>0$. Its translations preserve each component
of $M_z$ and hence the divisor $M_z$ with its multiplicities. They
would therefore preserve the isomorphism class of $N=\OO_B(M_z)$,
whose translation stabilizer is finite because $N$ is ample. We
conclude that $\varphi=0$, and \eqref{eq:constant} holds with $c=c_0$.
\end{proof}

\section{Monodromy of the canonical cover}\label{sec:monodromy}

\begin{lemma}\label{lem:blocks}
Let $L/K$ be a separable extension of degree four, and let $\mathcal E$
be a nonempty monodromy-invariant set of unordered pairs of distinct
$K$-embeddings of $L$ into a separable closure of $K$. Suppose that
$\mathcal E$ is stable under taking complements. The graph with these
four embeddings as vertices and $\mathcal E$ as edge set is a perfect
matching, a four-cycle, or the complete graph. In the first two cases,
there is a $K$-automorphism of $L$ interchanging the vertices of each
edge of the matching, where in the four-cycle case one takes the
matching formed by the two omitted edges.
\end{lemma}
\begin{proof}
The six edges form three complementary pairs, each of which is a
perfect matching. Taking one, two, or three such pairs gives exactly
the three graphs in the statement. In the first two cases the indicated
matching is monodromy invariant.

Choose a Galois closure $N/K$ containing $L$, let $G=\Gal(N/K)$,
and put $H=\Gal(N/L)$. The embeddings are indexed by the left
cosets $G/H$. Let $J$ be the stabilizer of the block containing $H$
in the partition defined by the matching. Transitivity gives
\[
                  H\subset J\subset G,\qquad [J:H]=[G:J]=2.
\]
For $M=N^J$, the extension $L/M$ is separable quadratic. Its
nonidentity automorphism is a $K$-automorphism of $L$. By
precomposition it sends $gH$ to $gjH$, where $j\in J\setminus H$.
Since $H$ is normal in $J$, this exchanges the two vertices in
each block.
\end{proof}

\begin{lemma}\label{lem:automorphism}
Every birational self-map of a smooth minimal surface of general
type is regular. In the situation of \eqref{eq:quartic}, every
automorphism of $k(Y)$ fixing $g^*k(\PP^2)$ is induced by an
automorphism of $Y$ over $\PP^2$.
\end{lemma}
\begin{proof}
Resolve the graph of a birational self-map of $X$ and contract
successively any $(-1)$-curve exceptional for both projections.
This gives a common smooth resolution $u,v:W\to X$ with no such
curve. If $u$ is not an isomorphism, its exceptional locus contains
a $(-1)$-curve $E_0$. This curve is not $v$-exceptional. Write
$K_W=v^*K_X+F_v$ with $F_v$ effective and $v$-exceptional.
Since $K_X$ is nef and $E_0$ is not a component of $F_v$, we have
$K_W\cdot E_0\ge0$, contrary to adjunction. Thus $u$ is an
isomorphism, and the same argument applies to $v$.

Now let $\tau$ be an automorphism of $k(Y)=k(X)$ fixing
$g^*k(\PP^2)$. It induces an automorphism $\tau_X$ of $X$. The
canonical system is invariant under $\tau_X$, so its unique base
point $b$ is fixed. Hence $\tau_X$ lifts to the blowup $Y$ at $b$.
The lift commutes with $g$ on the generic point by the choice of
$\tau$, and therefore on all of $Y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that $X$ violates the inequality of the theorem. Apply the
preceding results to its quartic canonical map. Let
$\operatorname{Pair}_2(V/S_0)\to S_0$ denote the finite \'etale
cover parametrizing unordered pairs in the fibres of $V\to S_0$.
It has degree six. By Lemma~\ref{lem:selection} there is an
$S_0$-morphism
\[
                    h:T\longrightarrow\operatorname{Pair}_2(V/S_0)
\]
classifying the subcover $Z$. Since $T$ is integral and dominates
$S_0$, the closure of its image is a connected component $D$ of
the pair cover. Indeed, each component is integral, finite over
$S_0$ and of the same dimension as $S_0$. The complement involution
on the pair cover preserves $D$, since $h(z,-P)$ is the complement
of $h(z,P)$. Thus the geometric generic fibre of $D$ is a nonempty
monodromy-invariant set of edges stable under complementation.

The morphism on the pair cover sending $\{y_i,y_j\}$ to
$a(y_i)+a(y_j)$ is defined by \'etale descent. Its pullback along $h$
is constant by Proposition~\ref{prop:trace}. Since $h(T)$ is dense
in $D$, this morphism has value $c$ everywhere on $D$. After
shrinking $U$ by an inversion-stable open, we may also assume that
each $Q_P$ meets $S_0$. Indeed, the complement of $S_0$ contains
at most finitely many integral conics, and their inverse images
under $\mu$ are finite. Consequently $C_P\cap V$ is dense in
$C_P$ for every $P\in U$.

Apply Lemma~\ref{lem:blocks} to $L=k(Y)$ and $K=k(\PP^2)$. Write
$a_i=a(y_i)$ for the four Albanese values on the geometric generic
fibre of $g$. In the first two cases of that lemma, let $\tau_X$ and
$\tau_Y$ be the involutions of Lemma~\ref{lem:automorphism}.
On $V$ the action of $\tau_Y$ on pairs is determined by its action
on the geometric generic fibre: finite \'etale covers of the normal
integral variety $S_0$ are determined by their generic fibres.

\emph{A perfect matching.}
Label the two edges $\{1,2\}$ and $\{3,4\}$. Since $\tau_Y$ exchanges
the vertices of each edge, \eqref{eq:constant} gives
$a\circ\tau_Y=c-a$ on the geometric generic fibre, hence on $Y$.
Duality between $A$ and $B$ then gives $\tau_X^*P=-P$ for all
$P\in B$: translation by $c$ acts trivially on $\Pic^0(A)$ and
inversion acts as $-1$. Since $\tau_Y^*H=H$, the uniqueness of the
divisor in $|H+\pi^*P|$ gives $\tau_Y^*D_P=D_{-P}$. On the other
hand, $\tau_Y$ preserves each pair parametrized by $D$. By
Lemma~\ref{lem:selection}, it therefore preserves $C_P\cap V$ and
its closure $C_P$. Comparing the unique $H$-positive components of
$D_P$ and $D_{-P}$ gives $C_P=C_{-P}$, contrary to
Proposition~\ref{prop:quartic}.

\emph{A four-cycle.}
Label the edges $\{1,2\},\{2,3\},\{3,4\},\{4,1\}$. The equality
of their sums gives $a_1=a_3$ and $a_2=a_4$. The involution
associated with the omitted edges $\{1,3\}$ and $\{2,4\}$ now
satisfies $a\circ\tau_Y=a$. It follows as above that
$\tau_X^*P=P$ and $\tau_Y^*D_P=D_P$. Thus $\tau_Y$ preserves
$C_P$. But on the selected edges it acts by complementation.
Lemma~\ref{lem:selection} gives
$\tau_Y(C_P\cap V)=C_{-P}\cap V$, so $C_P=C_{-P}$, again a
contradiction.

\emph{The complete graph.}
All six sums $a_i+a_j$, $i<j$, are equal. Cancellation gives
$a_1=a_2=a_3=a_4$. In a Galois closure $N/K$ of $L/K$, these are
the conjugates of the $L$-point of $A$ defined by the generic
point of $Y$. Their equality implies that this point of $A(N)$
is $\Gal(N/K)$-invariant and hence comes from $A(K)$. Thus $a$
factors rationally through $\PP^2$. The resulting rational map
$\PP^2\dashrightarrow A$ extends to a morphism, whose restriction
to every projective line is constant. It is therefore constant
on $\PP^2$, contrary to $\dim a(Y)=2$.
\end{proof}

\section{The Albanese pencil}\label{sec:pencils}

We now assume that \(X\) is a smooth minimal projective surface of general
type with one-dimensional Albanese image. Let
\(f:X\to C\) be the Stein factorization of the Albanese morphism.
The morphism \(C\to\Alb(X)\) is nonconstant, so the smooth curve
\(C\) has genus \(b\geq1\). The universal properties of the
Albanese variety and the Jacobian give inverse homomorphisms
\(\Alb(X)\simeq\operatorname{Jac}(C)\): their composites are the
identity on the images of \(X\) and \(C\), respectively, and these
images generate the two abelian varieties. Here we fix compatible
base points on \(X\) and \(C\).

Let \(T\subset R^1f_*\OO_X\) be the torsion subsheaf and let \(V\)
denote its locally free quotient. Write \(t=\operatorname{length}(T)\)
and \(s=h^0(C,V)\).

\begin{proposition}\label{prop:pencil-bound}
If the general fibre of \(f\) has arithmetic genus \(g\), then
\[
 \qc=b+t+s,\qquad
 K_X^2\ \geq\ \frac{4g-4}{g}\bigl(p_g-s\bigr).
\]
In particular \(K_X^2\geq2p_g\) whenever \(s=0\).
\end{proposition}

\begin{proof}
Leray gives an exact sequence
\[
 0\longrightarrow H^1(C,\OO_C)\longrightarrow H^1(X,\OO_X)
 \longrightarrow H^0(C,R^1f_*\OO_X)\longrightarrow0 .
\]
Since \(T\) has finite support, \(h^0(C,T)=t\) and \(H^1(C,T)=0\).
Taking global sections of \(0\to T\to R^1f_*\OO_X\to V\to0\) gives
\(\qc=b+t+s\). The general fibre \(F\) is geometrically
integral. In fact \(k(C)\) is algebraically closed in \(k(X)\), and
a separating parameter of \(k(C)/k\) cannot become a \(p\)-th power
in \(k(X)\). It follows that \(k(X)/k(C)\) is separably generated.
The Hodge index theorem and nefness of \(K_X\) give \(K_XF>0\)
since \(F^2=0\) and \(K_X^2>0\). Adjunction gives \(2g-2=K_XF\);
in particular \(g\geq2\).

Fix a prime \(\ell\ne p\). Since \(b\geq1\), line bundles of
exact order \(N=\ell^n\) on \(C\) give connected cyclic \'etale
covers \(\pi_N:C_N\to C\) of arbitrarily large degree \(N\).
Put \(X_N=X\times_C C_N\) and let \(f_N:X_N\to C_N\) be the
induced fibration. The surface \(X_N\) is smooth and minimal,
and \(K_{X_N}^2=NK_X^2\), \(\chi(\OO_{X_N})=N\chi(\OO_X)\).
Flat base change gives \(R^1(f_N)_*\OO_{X_N}=\pi_N^*R^1f_*\OO_X\).
Applying the first equality over \(C_N\) and using
\(g(C_N)=1+N(b-1)\), we obtain
\[
 \begin{aligned}
 p_g(X_N)
 &=N\bigl(\chi(\OO_X)+b-1+t\bigr)+h^0(C_N,\pi_N^*V)\\
 &\geq N(p_g-s).
 \end{aligned}
\]
Apply the relative Noether inequality of Yuan--Zhang
\cite[Theorem~1.1]{YZ} to the nef line bundle \(K_{X_N}\),
of fibre degree \(2g-2\). It gives
\[
 p_g(X_N)\leq \frac{g}{4g-4}\,N K_X^2+g .
\]
Divide by \(N\) and let \(n\) tend to infinity. This proves the
inequality. If \(s=0\), the assertion follows from \(g\geq2\).
\end{proof}

If \(\Pic^0_{X/k}\) is reduced, its tangent space has dimension
\(\dim\Alb(X)=b\). Hence \(\qc=b\), so \(t=s=0\).
This proves Theorem~\ref{thm:pencils}\textup{(i)}.

\subsection{Finiteness of the exceptional characteristics}\label{subsec:finite-char}

\begin{lemma}\label{lem:elliptic-slope}
Let \(f:X\to C\) be the Albanese fibration, with \(C\) elliptic and
general fibre \(F\) of arithmetic genus \(g\). If \(W\) is a nonzero
semistable subbundle of \(f_*\omega_X\), of slope
\(\mu=\deg(W)/\operatorname{rk}(W)\), then
\[
 K_X^2\geq (2g-2)\mu ,
\]
with strict inequality when \(\operatorname{rk}(W)\geq2\).
\end{lemma}

\begin{proof}
Use the convention that \(\PP_C(W)\) parametrizes one-dimensional
quotients. A semistable vector bundle on an elliptic curve is strongly
semistable \cite[Theorem~2.1]{SunSS}. Thus the normalized tautological
class \(c_1(\OO_{\PP_C(W)}(1))-\mu\,q^*[c]\) is nef, where
\(q:\PP_C(W)\to C\) and \(c\in C(k)\)
\cite[Proposition~4.4]{BPnef} (in rank one the class is zero).

On a smooth resolution \(\pi:Y\to X\) of the base ideal of the
evaluation \(f^*W\to\omega_X\), its image is a line bundle
\(\pi^*\omega_X(-Z)\) for an effective divisor \(Z\). The resulting
quotient defines a morphism \(\phi:Y\to\PP_C(W)\) over \(C\).
Let \(N\) be the pullback of the normalized tautological class and
\(F_Y\) a general fibre on \(Y\). Then \(N\) is nef and
\[
 \pi^*K_X\equiv N+\mu F_Y+Z.
\]
Intersecting with \(\pi^*K_X\), which is nef and big, gives
\(K_X^2\geq(2g-2)\mu\). If \(\operatorname{rk}(W)\geq2\), the
geometric generic fibre is integral and the corresponding sections of
its canonical sheaf are linearly independent by flat base change.
Consequently \(\phi\) is nonconstant on that fibre, so \(N\cdot F_Y>0\).
The Hodge index theorem gives \(\pi^*K_X\cdot N>0\): otherwise the
nonzero numerical class \(N\) would have negative square, contrary
to nefness. This gives the strict inequality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:finite-char}]
Put \(n=p_g(X)\) and suppose \(K_X^2\leq2n-1\). We show that
\(n\geq5\) is impossible. For \(n\geq6\), the canonical image cannot
be a curve by Liedtke's bound \(K_X^2\geq3n-6\)
\cite[Theorem~1.1]{LieCan}. If \(n=5\), the same proof gives the
slightly stronger bound \(K_X^2\geq10\) for a canonical pencil, as
follows. With base points the proof gives \(K_X^2\geq3(n-1)=12\)
(the two exceptional moving-part parameters there have \(a=1\) or
\(a=2\), whereas here \(a=n-1=4\)). Without base points, the pencil
has moving part of degree \(a\geq n-1=4\) on its base, and the
cases of fibre genus at least three or a reduced horizontal fixed
part give \(K_X^2\geq4a\) or \(K_X^2\geq3a-2\), respectively.
In the remaining case the horizontal fixed part is twice a section
\(S\). With \(b_{\mathrm{can}}\) the genus of the canonical pencil
base, Liedtke's calculation gives
\[
 K_X\cdot S\geq b_{\mathrm{can}}-2+(a+1)/2\geq1/2.
\]
Since this is an integer, \(K_X^2\geq2K_X\cdot S+2a\geq10\).
In every case the canonical image therefore has dimension two.

The degree-two homogeneous coordinate space of this nondegenerate
image injects into \(H^0(X,2K_X)\), and has dimension at least
\(3n-3\) by Lemma~\ref{lem:hilbert}. Ekedahl's vanishing applies
also in characteristic two: as in the proof of
Lemma~\ref{lem:basic}, its possible exceptions are rationally
dominated by a Frobenius twist of a rational or K3 surface and have
constant Albanese map. Thus \(H^1(X,2K_X)=0\) by Serre duality and
Riemann--Roch gives
\[
 3n-3\leq h^0(X,2K_X)=K_X^2+\chi .
\]
It follows that \(\chi\geq n-2>0\) and \(\qc\leq3\).
Use \(b,t,s,g\) as in Proposition~\ref{prop:pencil-bound}; in
particular \(s\leq2\). If \(n\geq6\), then \(K_X^2<3\chi\), so the
Albanese fibre has genus two or three by
\cite[Theorem~4.3]{YZ}. If \(n=5\), the pencil bound gives
\[
 9\geq K_X^2\geq 3\,\frac{4g-4}{g},
\]
hence \(g\leq4\).

\smallskip\noindent
\textit{Fibre genus two.}
The pencil bound forces \(s\geq1\), so \(b\leq2\).
Write \(E=f_*\omega_X\). Relative duality gives
\(E\simeq V^\vee\otimes\omega_C\); thus \(s>0\) gives a nonzero
map \(E\to\omega_C\). Its kernel is a line bundle \(L\) with
\(h^0(C,L)\geq n-b>b\). By Serre duality \(L\) is nonspecial,
since otherwise it would inject into \(\omega_C\). Riemann--Roch
now gives \(a:=\deg L\geq n-1\).
Evaluation gives \(K_X\sim f^*L+D\) with \(D\) effective, so
\(D\cdot F=2\) and \(K_X\cdot D\leq1\).
Every horizontal prime curve \(H\) has \(K_X\cdot H\geq1\):
its normalization has genus at least one because it maps onto
\(C\); if \(K_X\cdot H=0\), Hodge index gives \(H^2<0\), contrary
to adjunction. Consequently \(D\) has exactly one horizontal
component \(H\), with multiplicity one, \(H\cdot F=2\) and
\(K_X\cdot H=1\). Adjunction gives \(H^2\geq-1\), and hence
\[
 1=2a+H^2+(D-H)\cdot H\geq 2a-1>1,
\]
a contradiction.

\smallskip\noindent
\textit{Fibre genus three or four.}
The pencil bound forces \(s=2\): if \(s\leq1\),
then \(K_X^2\geq\frac83(n-1)>2n-1\).
Thus \(b=1\), \(t=0\), and \(\qc=3\).
By relative and Serre duality, \(h^1(C,E)=s=2\), and by
Riemann--Roch on the elliptic base, \(\deg E=n-2\).
Choose two independent maps \(E\to\OO_C\), and let \(U\) be
the kernel of the map they define to \(\OO_C^{\oplus2}\).
If that map has generic rank two, its image has nonpositive
degree, so \(\operatorname{rk}U=g-2\) and \(\deg U\geq n-2\).
If it has generic rank one, its image is a line bundle \(J\)
whose dual has two independent sections. On an elliptic curve
this implies \(\deg J\leq-2\). In that case
\(\operatorname{rk}U=g-1\) and \(\deg U\geq n\).

Take the first Harder--Narasimhan subbundle \(W\) of \(U\), so
\(\mu(W)\geq\mu(U)\). For \(g=3\), both rank cases give
\(\mu(W)\geq n/2\), since \(n\geq5\). By
Lemma~\ref{lem:elliptic-slope}, \(K_X^2\geq4(n/2)=2n\),
a contradiction. For \(g=4\) we have \(n=5\), and both rank
cases give \(\mu(W)\geq3/2\). If \(W\) has rank one, the
integer \(\mu(W)\) is at least two and the lemma gives
\(K_X^2\geq12\). Otherwise its strict inequality gives
\(K_X^2>6(3/2)=9\). This excludes the last case.

Therefore every counterexample has \(p_g\leq4\) and
\(1\leq K_X^2\leq7\). In odd characteristic,
Proposition~\ref{prop:pg4-odd} below excludes \(p_g=4\), giving
\(p_g\leq3\) and \(1\leq K_X^2\leq5\).
For each integer \(m\geq1\), Liedtke
\cite[Theorem~3.3]{LiePic} gives an integer \(P(m)\) such that
every smooth minimal surface of general type with \(K_X^2=m\)
in characteristic \(p\geq P(m)\) has reduced \(\Pic^0_{X/k}\).
Take \(p_0=\max\{3,P(1),P(2),P(3),P(4),P(5)\}\).
Any counterexample in characteristic \(p\geq p_0\) would then
have reduced Picard scheme, contrary to
Theorem~\ref{thm:pencils}\textup{(i)}.
\end{proof}

The bound \(P(m)\) in \cite[Theorem~3.3]{LiePic} is ineffective.
Thus Corollary~\ref{cor:finite-char} gives no explicit list of the
exceptional primes. The next section shows that \(2\) belongs to this
set.

\begin{proposition}\label{prop:pg4-odd}
Suppose \(\dim a_X(X)=1\), \(p_g=4\), and \(K_X^2\leq7\).
Then the characteristic is two.
\end{proposition}

\begin{proof}
We first exclude a two-dimensional canonical image in odd
characteristic. The quadratic Hilbert function and vanishing argument
used above gives \(9\leq K_X^2+\chi\); in particular \(\qc\leq3\).
We keep the notation \(E=f_*\omega_X\), \(b,t,s,g\) of the Albanese
pencil, where \(f:X\to C\).

If \(g=2\), Proposition~\ref{prop:pencil-bound} gives \(s\geq1\)
and \(b\leq2\). The kernel \(L\) of a nonzero map \(E\to\omega_C\)
has \(h^0(C,L)\geq4-b\). When \(b=1\) this gives \(\deg L\geq3\).
A line subbundle of degree \(a\geq3\) is impossible: as in the
genus-two argument above, evaluation gives \(K_X\sim f^*L+D\),
where \(D\) has just one horizontal prime \(H\), with
\(H\cdot F=2,\ K_X\cdot H=1,\ H^2\geq-1\). This would give
\(1\geq2a-1\).
When \(b=2\), necessarily \(s=1,\ t=0,\ \qc=3\) and
\(\deg E=4\) by relative duality and Riemann--Roch.
If \(\deg L<3\), the inequality \(h^0(C,L)\geq2\) and
Riemann--Roch give \(L\simeq\omega_C\); the image of the map also
has degree two, hence is \(\omega_C\). The connecting map
\(H^0(C,\omega_C)\to H^1(C,\omega_C)\) is zero, since
\(h^0(C,E)=4\). By Serre duality this connecting map pairs the
extension class in \(H^1(C,\OO_C)\) with \(H^0(C,\omega_C)\),
so \(E\simeq\omega_C^{\oplus2}\).
Resolve the base ideal of the evaluation
\[
 f^*(E\otimes\omega_C^{-1})\longrightarrow \omega_X\otimes f^*\omega_C^{-1}
\]
and let \(M\) be its moving class. It is nef and \(M\cdot F=2\):
the full canonical pencil on the regular genus-two generic fibre
has no fixed divisor, since removing a nonzero fixed divisor would
give a morphism of degree at most one to \(\PP^1\).
The pullback of \(K_X\) is \(M+2F\) numerically plus an effective
divisor. Since both classes are nef, \(K_X^2\geq(M+2F)^2\geq8\).

Suppose \(g\geq3\). The pencil bound forces \(s=2\), and hence
\(b=1,\ t=0,\ \qc=3\). Thus \(E\) has degree two on the elliptic
curve \(C\). As above, the kernel \(U\) of two independent maps
\(E\to\OO_C\) has rank \(g-2\) and degree at least two if the
combined map has rank two, and rank \(g-1\) and degree at least
four if it has rank one. For \(g=3\) its maximal slope is at least
two in either case, contradicting Lemma~\ref{lem:elliptic-slope}.
For \(g\geq4\), no positive-degree line subbundle \(L\subset E\)
exists: Lemma~\ref{lem:elliptic-slope} excludes it except
possibly when \(g=4,\ \deg L=1\). In that case evaluation gives
\(K_X\sim f^*L+D\), with \(D\cdot F=6\) and \(K_X\cdot D\leq1\).
As before, \(D\) has a single horizontal prime \(H\), of
multiplicity one, with \(K_X\cdot H=1\) and \(H^2\geq-1\).
Intersecting with \(H\) gives \(1\geq6-1\), a contradiction.

For completeness, filter the positive-slope part \(U_+\) of \(U\)
by its Harder--Narasimhan subbundles \(U_i\), of ranks \(r_i\),
with successive slopes \(\mu_1>\cdots>\mu_l>0\).
If \(\mu_1>1\), Riemann--Roch after twisting \(U_1\) by the
inverse of a degree-one line bundle would give a positive-degree
line subbundle of \(E\) after saturation. Thus \(\mu_1\leq1\).
No positive-slope graded piece has rank one, since its slope
would then be one and it would have to be the first piece.

On a common resolution of the evaluations of the \(U_i\), let
\(M_i\) be their moving classes and \(Z_i\) their fixed divisors.
Then \(M_i=\pi^*K_X-Z_i\), the \(Z_i\) decrease, and \(N_i=M_i-\mu_iF\)
is nef. Indeed, every slope of \(U_i\) is at least \(\mu_i\),
and all its semistable graded pieces on the elliptic base are
strongly semistable; hence the normalized tautological class on
\(\PP_C(U_i)\) is nef by the minimal-slope criterion
\cite[Proposition~4.4]{BPnef}. Write \(d_i=M_i\cdot F\).
Clifford's inequality \cite[Theorem~2.5]{YZ} on the integral
Gorenstein geometric generic fibre gives \(d_i\geq2(r_i-1)\) for the moving series: its
base-point-free line bundle injects into the canonical bundle, so
it is special, and it has at least \(r_i\) independent sections.
Set \(N_{l+1}=\pi^*K_X\), \(\mu_{l+1}=0\) and \(d_{l+1}=2g-2\).
Intersecting \(N_{i+1}-N_i\geq(\mu_i-\mu_{i+1})F\) with the nef
class \(N_i+N_{i+1}\) and summing gives
\[
 K_X^2\geq\sum_{i=1}^{l}(d_i+d_{i+1})(\mu_i-\mu_{i+1}).
\]
For \(i<l\), the difference \(r_{i+1}-r_i\geq2\) gives
\(d_i+d_{i+1}\geq4r_i\). The same holds for \(i=l\) if
\(r_l\leq g-2\); otherwise the lower bound is \(4r_l-2\).
Since \(\sum_i r_i(\mu_i-\mu_{i+1})=\deg U_+\geq\deg U\),
we obtain \(K_X^2\geq4\deg U_+\geq8\) in the rank-two
image case, and \(K_X^2\geq4\deg U_+-2\mu_l\geq14\) in the
rank-one image case. This excludes a two-dimensional canonical image.

The canonical map therefore defines a pencil. Write the moving
part on \(X\) numerically as \(aG\), where \(G\) is a general member
of the pencil with connected fibres after resolution, pushed down
to \(X\). The line bundle defining the moving system on the
Stein base has degree \(a\geq3\). If the pencil has a base point,
\(G^2\geq1\) on \(X\), giving \(K_X^2\geq a K_X\cdot G
\geq a^2G^2\geq9\). Otherwise \(G\) is a fibre on \(X\),
and \(K_X\cdot G=2p_a(G)-2\geq2\). Hence \(a=3\) and
\(p_a(G)=2\). A line bundle of degree three with at least four
sections on the smooth Stein base forces that base to be rational.
We have a fibration \(h:X\to\PP^1\) with
\(K_X\sim3G+H+V\), where \(H\) and \(V\) are the horizontal
and vertical fixed parts for \(h\). Here \(H\cdot G=2\) and
\(K_X\cdot(H+V)\leq1\). If \(H\) were prime, intersecting
\(K_X\) with it would give \(K_X\cdot H-H^2\geq6\), whereas
adjunction gives \(K_X\cdot H+H^2\geq-2\), a contradiction.
Thus \(H\) consists of one section with multiplicity two or
two sections. Every such section is rational and maps to a
point of \(C\).

The pencils are distinct, so \(h\) is nonconstant on the
Albanese generic fibre \(F\). Its degree \(d=F\cdot G\)
is at least two, since \(p_a(F)\geq2\) and a finite degree-one
map to a smooth rational curve is an isomorphism. Hence
\(2g-2=K_X\cdot F\geq3d\geq6\), and
Proposition~\ref{prop:pencil-bound} gives \(s\geq2\) and
\(\qc\geq3\).

Let \(K=k(\PP^1)\) and let \(D=X_\eta\) be the regular
geometrically integral genus-two generic fibre of \(h\).
The map \(u:D\to C_K\) induced by \(f\) is finite. The
normalization of the geometric fibre has genus at least \(b\):
factor the induced map to \(C_{\overline K}\) into a relative
Frobenius and a separable map and apply Hurwitz.
If \(b=2\), \(D\) is smooth, and the separable factor has
degree one by Hurwitz. For some \(e\), this gives
\(D^{(p^e)}\simeq C_K\). Let \(C^{(-e)}\) be the inverse
Frobenius twist of \(C\) over \(k\). The isomorphism gives
\(D\simeq C^{(-e)}_K\) after a purely inseparable extension
adjoining \(p^e\)-th roots. It descends to \(K\), since the
isomorphism scheme between smooth genus-two curves is finite
\'etale. Then \(X\) is birational to \(C^{(-e)}\times\PP^1\),
which is not of general type. Thus \(C\) is elliptic.

\smallskip\noindent
\textit{The separable case.}
Assume \(u\) is separable. Then \(D\) is smooth: otherwise the
normalization after base change to \(K^{\mathrm{perf}}\) has
genus one and its map to \(C_{K^{\mathrm{perf}}}\) is finite
\'etale by Hurwitz. Invariance of finite \'etale covers under
purely inseparable base change, also applied to the generic
points, descends this cover to a finite \'etale cover of \(C_K\)
with function field \(k(D)\). Normality identifies it with \(D\),
a contradiction.

Because \(h\) has a section, Raynaud's cohomological flatness
criterion \cite[Th\'eor\`eme~7.2.1]{Raynaud} and relative duality
give \(R^1h_*\omega_X=\omega_{\PP^1}\). Leray thus gives
\(h^1(\PP^1,h_*\omega_X)=\qc\). The rank-two bundle
\(h_*\omega_X\) splits on \(\PP^1\). Only one summand has sections,
since the canonical map is constant on the generic fibre; there are
four sections, so the splitting is \(\OO(3)\oplus\OO(-\qc-1)\).
Since \(\qc\geq3\), after twisting by \(\OO(2)\) still only the
first summand contributes. Thus every section of
\(\omega_{X/\PP^1}=\omega_X(2G)\) restricts to a multiple of
the canonical section on \(D\) cut out by \(H|_D\).
In particular, the pullback of a nonzero regular differential
on \(C\), via \(\Omega^1_{X/\PP^1}\to\omega_{X/\PP^1}\),
gives the ramification divisor of \(u\) on \(D\).
Its support is contained in the sections in \(H\); their
images in \(C\) are constant. Its degree is two by Hurwitz.
Since \(p\) is odd, wild ramification would contribute at least
\(p\) to the different at one point. The cover is therefore tame,
with a constant branch locus.

By invariance of the tame fundamental group under algebraically
closed base field extension \cite[Theorem~1.1]{Landesman},
the geometric cover is the base change of a cover \(D_0\to C\)
over \(k\). The isomorphism of covers descends to a finite
separable extension of \(K\), because it is an isomorphism of
finite \'etale covers on the complement of the branch locus.
The deck group of \(D_0\to C\) has order prime to \(p\).
Indeed, an order-\(p\) subgroup would preserve the nonempty
ramification locus of at most two points, hence fix a ramification
point. Factoring the cover through the quotient by that subgroup
would make the ramification index there divisible by \(p\).
As all the deck transformations are defined over \(k\), the descent
cocycle defines a homomorphism to this group with image \(\Gamma\).
Taking the smooth projective curve \(B\) for the corresponding
Galois extension of \(K\), we obtain a birational model
\((D_0\times B)/\Gamma\) of \(X\) with \(B/\Gamma=\PP^1\).
If \(\Gamma\) is trivial then \(X\) is birationally ruled.
Otherwise \(D_0/\Gamma\) has genus one: it maps to \(C\), and
Hurwitz excludes genus at least two for a nontrivial quotient
of a genus-two curve. The quotient surface has rational singularities: a point stabilizer
is a tame subgroup of the automorphisms of a smooth curve fixing
a point, hence is cyclic, and its diagonal action in local
parameters gives a cyclic quotient singularity. Taking
\(\Gamma\)-invariants is exact. K\"unneth therefore gives
\[
 \qc=h^1(D_0/\Gamma,\OO)+h^1(B/\Gamma,\OO)=1,
\]
contrary to \(\qc\geq3\).

\smallskip\noindent
\textit{The inseparable case.}
Take a nonzero regular differential \(\eta\) on \(C\) and a
rational coordinate \(z\) on the base of \(h\). The relative
differential of \(u\) vanishes, so \(f^*\eta=A\,dz\) in
\(\Omega^1_{k(X)/k}\) for \(A\in k(X)\). Since \(f^*\eta\) is
closed, \(dA\wedge dz=0\), i.e. \(d_{k(X)/K}A=0\).
On the normalization of the geometric generic fibre, \(A\) is
therefore a \(p\)-th power. We show that \(A\) is constant
there. Wherever \(D\) is geometrically smooth, \(dz\) generates
a subbundle of \(\Omega_X^1|_D\), so regularity of \(f^*\eta\)
implies regularity of \(A\). In particular, if \(D\) is smooth,
\(A\) is constant.

Otherwise the geometric normalization has genus one, and Tate's
genus-change formula \cite{TateGenus} forces \(p=3\).
The geometric fibre is unibranch, since normalization after a
purely inseparable base change of the regular curve \(D\)
is radicial, and subsequent separable base change preserves
normality. The total \(\delta\)-invariant is one, so there is exactly
one cusp with completed local equation \(y^2=x^3\).
On \(D_{\overline K}\) the conormal presentation
\[
 \OO_{D_{\overline K}}\xrightarrow{\,dz\,}
 (\Omega_X^1|_D)_{\overline K}\longrightarrow
 \Omega^1_{D_{\overline K}/\overline K}\longrightarrow0
\]
identifies the ideal of the coefficients of \(dz\) with the first
Fitting ideal of the geometric fibre differentials. At the cusp
this ideal is \((y)\), by the displayed local equation in
characteristic three. On the normalization its order is three.
Since \(A\,dz\) is regular, \(A\) has a pole of order at most
three there and has no other poles. Its cube root has at most one
simple pole on the smooth genus-one normalization, so Riemann--Roch
forces the cube root, and hence \(A\), to be constant.

In both cases \(A\in K\), because \(K\) is algebraically closed
in \(k(X)\). Restrict \(f^*\eta=A\,dz\) to a section of the canonical
pencil on the open set where \(A\,dz\) is regular. The section maps
to a point of \(C\), whereas \(h\) maps it isomorphically onto
\(\PP^1\). Thus \(A=0\). This contradicts the separability of
\(f\), which follows from the geometric integrality of its
generic fibre. This completes the proof.
\end{proof}

\section{A counterexample in Albanese dimension one}\label{ex:section}

\begin{proposition}\label{ex:theorem}
Over \(k=\overline{\mathbf F}_2\) there exists a smooth projective minimal
surface \(X\) of general type whose Albanese morphism is a fibration onto
the elliptic curve \(B\colon y^2+y=x^3\). Its invariants are
\[
 K_X^2=3,\qquad \chi(\OO_X)=1,\qquad p_g(X)=\qc(X)=2,
 \qquad \qa(X)=1.
\]
The geometric generic fibre is an integral curve of arithmetic genus two
with rational normalization. In particular, \(\Pic^0_{X/k}\) is
nonreduced and \(K_X^2<2p_g(X)\).
\end{proposition}

\subsection{A double cover of a ruled surface}
Let \(o\) be the point at infinity of \(B\), let
\(\mathcal A=\OO_B(o)\), and take the projective bundle of
one-dimensional quotients
\[
 p\colon Y=\PP_B(\OO_B\oplus\mathcal A)\longrightarrow B.
\]
Write \(H\) for the tautological class and \(F=p^{-1}(o)\). Then
\[
 H^2=H\cdot F=1,\qquad F^2=0,\qquad K_Y=-2H+F,\qquad
 p_g(Y)=\chi(\OO_Y)=0.
\]
The quotient onto \(\OO_B\) gives a section of class \(H-F\).
Since \(H\cdot(H-F)=0\) and \(H=(H-F)+F\), the divisor \(H\) is nef.

Use the standard frame of \(\mathcal A\) on \(B\setminus\{o\}\) and
let \(u\) be the affine fibre coordinate on the chart where the coordinate
of the trivial summand is nonzero. Consider the equation
\begin{equation}\label{ex:cover}
 z^2=x+u+(x+1)u^3+x^2u^5+y(x+1)u^6.
\end{equation}
In the other fibre chart, with \(v=1/u\) and \(\zeta=z/u^3\), it becomes
\begin{equation}\label{ex:fibre-infinity}
 \zeta^2=xv^6+v^5+(x+1)v^3+x^2v+y(x+1).
\end{equation}
At \(o\) use the uniformizer \(t=x/y\) and put \(h=t^2x\).
Then \(h(o)=1\), \(h^2+h=t^3\), \(y=t^{-3}h\), and
\(x+t^{-2}=t/h\). Passing to the frame \(t^{-1}\) of \(\mathcal A\),
put \(U=u/t\) and \(Z=z+t^{-1}\). Direct substitution gives
\begin{equation}\label{ex:base-infinity}
 \begin{split}
 Z^2=G(t,U)
   &=t\bigl[h^{-1}+U+hU^3+h^2(U^5+U^6)\bigr]\\
   &\quad+t^3(U^3+hU^6).
 \end{split}
\end{equation}
This equation is regular near \(o\). At \(U=\infty\) its right-hand side
is \(V^6G(t,V^{-1})\) in the coordinates \(V=1/U\) and \(ZV^3\).
These four equations glue to a finite flat cover \(\pi\colon W\to Y\).
Modulo the subsheaf \(\OO_Y\), their local generators transform as
sections of \(\OO_Y(-3H)\). Thus
\[
 0\longrightarrow\OO_Y\longrightarrow\pi_*\OO_W
       \longrightarrow L^{-1}\longrightarrow0,\qquad L=\OO_Y(3H).
\]
The \(u\)-derivative in \eqref{ex:cover} is
\(1+(x+1)u^2+x^2u^4\). The right-hand side is therefore a nonsquare
in \(k(Y)\), so \(W\) is integral and the cover is purely inseparable.

We record the effect of a blowup on this presentation. For a finite
flat double cover as above, finite flat duality gives
\(\omega_W=\pi^*(\omega_Y\otimes L)\). Indeed, the local functional
which takes the coefficient of \(z\) in \(a+bz\) generates the
relative dualizing module. Hence
\begin{equation}\label{ex:double}
 \chi(\OO_W)=2\chi(\OO_Y)+\tfrac12 L\cdot(K_Y+L),\qquad
 p_g(W)=h^0(Y,K_Y+L)\quad\text{if }p_g(Y)=0.
\end{equation}
Here \(p_g(W)\) denotes \(h^0(W,\omega_W)\). The second equality follows
by tensoring the displayed exact sequence with \(\omega_Y\otimes L\).
Suppose a local equation \(z^2=f(r,s)\), after translating \(z\), has
\(f\in(r,s)^{2m}\). Blow up the origin. In the chart \(s=rw\), divide
\(z\) by \(r^m\), and make the corresponding change in the other chart.
If \(\sigma\) denotes the blowup and \(E\) its exceptional curve, the
new bundle and adjoint divisor are
\[
 L'=\sigma^*L-mE,\qquad
 K_{Y'}+L'=\sigma^*(K_Y+L)+(1-m)E.
\]
The new equations define the normalization in \(k(W)\) whenever they
are normal. By \eqref{ex:double}, the change in \(\chi\) is
\(-m(m-1)/2\).

\subsection{Resolution}
We first consider the fibre above \(o\). The coefficient of \(t\) in
\eqref{ex:base-infinity} along this fibre is
\[
 1+U+U^3+U^5+U^6=(U^2+U+1)^3.
\]
The only singular points there lie over \(U=a,a^2\), where
\(a^2+a+1=0\). The leading coefficient at \(U=\infty\) is one.
At \(U=a\), put \(v=U-a\). Using \(h=1+t^3+O(t^6)\), one finds
that the first homogeneous part of \(G(t,a+v)\) is
\(tv^3+a^2t^3v\), of degree four. Blow up \((t,v)\) and take \(m=2\).
In the chart \(v=tw\), the equation becomes
\[
 (Z/t^2)^2=w^3+a^2w+t(w^4+a^2w)+O(t^2).
\]
On the exceptional divisor the \(w\)-derivative vanishes only at \(w=a\).
There the \(t\)-derivative equals \(a^4+a^3=a^2\ne0\).
In the complementary chart \(t=vs\) the equation on the exceptional
divisor is \((Z/v^2)^2=s+a^2s^3\), with \(s\)-derivative one at
the remaining direction \(s=0\). This blowup resolves the point.
Replacing \(a\) by \(a^2\) gives the resolution at the second point.
Denote the two blowups by \(\sigma\colon Y_1\to Y\), their exceptional
curves by \(E_1,E_2\), and the strict transform of \(F\) by \(F_1\).
Then
\begin{equation}\label{ex:adjoint}
 F_1^2=-2,\qquad
 K_{Y_1}+L_1=\sigma^*(H+F)-E_1-E_2=\sigma^*H+F_1.
\end{equation}

We determine the remaining singular points. On \(B\setminus\{o\}\)
the differential \(dx\) is a local basis and \(dy=x^2dx\).
For the right-hand side \(f\) of \eqref{ex:cover} we obtain
\[
 f_u=1+(x+1)u^2+x^2u^4,\qquad f_x=1+u^3+(y+x)^2u^6.
\]
At \(u=0\) the surface is smooth. For \(w=1/u\ne0\) the critical
equations are
\[
 w^4+(x+1)w^2+x^2=0,\qquad
 w^6+w^3+(y+x)^2=0,\qquad y^2+y=x^3.
\]
The first gives \(x^2=xw^2+w^4+w^2\) and \(x^3=xw^2+w^6+w^4\).
Substitution in the other two equations gives \(y=w^3+w^2\) and then
\(x=w+1\). Conversely these values give a solution for each root of
\((w+1)(w^3+w+1)=0\). There are four distinct nonzero roots.
At each of the four points the mixed derivative is
\(f_{xu}=u^2\ne0\). Translating \(z\) removes constant and quadratic
square terms, so the quadratic tangent equation is \(z^2=c\,r s\)
with \(c\ne0\). One blowup with \(m=1\) resolves the point: in
the chart \(s=rw\) the new equation restricts to \(z_1^2=cw\) on
the exceptional divisor, and the other chart has the same form.

At \(v=0\) in \eqref{ex:fibre-infinity} the two derivatives are
\(x^2\) and \((y+x)^2\). The remaining singular point thus lies above
\((x,y,v)=(0,0,0)\). Since \(y=x^3+O(x^6)\), its equation is
\[
 \zeta^2=v^3+x^2v+x^3+O\bigl((x,v)^4\bigr).
\]
The binary cubic has three distinct linear factors. In the chart
\(v=xw\) of the blowup with \(m=1\), the equation is
\[
 (\zeta/x)^2=x(w^3+w+1)+O(x^2).
\]
At each root of \(w^3+w+1\) the mixed derivative \(w^2+1\)
is nonzero. This gives three ordinary double points, each resolved
by one more blowup with \(m=1\). At the remaining direction \(x/v=0\)
the coefficient of \(v\) in the other chart is one.

The original hypersurface has only isolated singularities, hence is
normal by Serre's criterion. The same argument applies to the
intermediate equations, whose remaining singular points were listed
above. Altogether there are two operations with \(m=2\) above \(o\)
and eight with \(m=1\) away from \(F_1\). Write
\(\beta\colon Y_2\to Y_1\) for the latter blowups. The resulting smooth
projective surface \(S\) has a finite flat purely inseparable cover
\(\rho\colon S\to Y_2\), and
\begin{equation}\label{ex:canonical}
 K_S=\rho^*\beta^*(\sigma^*H+F_1).
\end{equation}

\subsection{The minimal surface}
Initially \(\chi(\OO_W)=\tfrac12(3H)\cdot(H+F)=3\). The two operations
with \(m=2\) give \(\chi(\OO_S)=1\). By \eqref{ex:adjoint} and
\eqref{ex:canonical},
\[
 K_S^2=2(\sigma^*H+F_1)^2=2(1+2-2)=2.
\]
To compute \(p_g(S)\), it suffices by \eqref{ex:double} to find the
sections of \(H+F\) vanishing at the two points blown up on \(F\).
Since \(p_*\OO_Y(H+F)=\mathcal A\oplus\mathcal A^2\), the space of
sections has dimension three. Bases on \(B\) for the two summands are
\(1\) and \(1,x\), respectively. In the trivialization used in
\eqref{ex:base-infinity}, the three sections are \(t,t^2U,hU\).
Their evaluations at \(U=a,a^2\) have rank one. Thus \(p_g(S)=2\)
and \(h^1(S,\OO_S)=2\).

Let \(R\) be the reduced inverse image of \(F_1\) on \(S\), identifying
\(F_1\) with its strict transform on \(Y_2\). Away from \(E_1,E_2\)
the local equation along \(F_1\) is \(Z^2=t\cdot\text{unit}\).
At its intersection with either exceptional curve use the chart \(t=vs\)
above. The strict transform is \(s=0\), and the equation is
\((Z/v^2)^2=s\cdot\text{unit}\) at \(v=s=0\). Thus \(R\to F_1\)
is an isomorphism, \(\rho^*\beta^*F_1=2R\), and
\(4R^2=2F_1^2=-4\). Contract \(R\) to a smooth point and denote the
contraction by \(\tau\colon S\to X\). The smooth projective surface
\(X\) has
\[
 K_X^2=3,\qquad \chi(\OO_X)=1,\qquad p_g(X)=\qc(X)=2.
\]
Indeed \(K_S=\tau^*K_X+R\), and the cohomology of the structure
sheaf is unchanged by the contraction. Moreover,
\[
 \tau^*K_X=\rho^*\beta^*D,\qquad D=\sigma^*H+\tfrac12F_1.
\]
For every irreducible curve other than \(F_1\), both summands of \(D\)
have nonnegative intersection with that curve. On \(F_1\) their
intersections sum to \(1+\tfrac12(-2)=0\). Hence \(K_X\) is nef,
and \(K_X^2=3>0\) makes it big. This proves minimality and general type.

\subsection{The Albanese fibration}
The finite radicial map \(\rho\) is a universal homeomorphism and
preserves \(\ell\)-adic cohomology for \(\ell\ne2\). Point blowups
preserve the first Betti number, so
\[
 b_1(X)=b_1(S)=b_1(Y_2)=b_1(B)=2.
\]
Consequently \(\qa(X)=1\), whereas the tangent space to \(\Pic^0_{X/k}\)
has dimension \(\qc(X)=2\). In particular \(\Pic^0_{X/k}\) is nonreduced.

The morphism \(S\to B\) contracts \(R\), and hence induces
\(f\colon X\to B\). Since \(p_*\OO_Y(-3H)=0\), the structure algebra
of the original double cover gives \((p\pi)_*\OO_W=\OO_B\).
Normality of \(W\) and \(X\) now gives \(f_*\OO_X=\OO_B\). With
compatible origins, \(f\) factors through a surjective homomorphism
\(\Alb(X)\to B\). This is an isogeny of elliptic curves, and its
degree is one since \(k(B)\) is algebraically closed in \(k(X)\).
Thus \(B\) is the Albanese variety of \(X\) and \(f\) is its Albanese
morphism.

Over the generic point of \(B\) all the modifications are isomorphisms.
The structure algebra on \(\PP^1_{k(B)}\) is an extension of
\(\OO(-3)\) by \(\OO\), so the generic fibre has Euler characteristic
\(-1\) and arithmetic genus two. Let \(\Omega=\overline{k(B)}\) and
write \(P(u)\) for the right-hand side of \eqref{ex:cover}.
Its derivative is nonzero over \(\Omega\). Thus
\(\Omega(u,\sqrt{P(u)})\) is a nontrivial intermediate field in
\(\Omega(\sqrt u)/\Omega(u)\), an extension of degree two. It follows
that the geometric generic fibre is integral with rational normalization.
Its two singular points are unibranch: the double cover is radicial
and its normalized map to \(\PP^1_\Omega\) is purely inseparable.
They lie at the two distinct roots of
\(1+\sqrt{x+1}\,u+xu^2\), the square root of \(P'(u)\). Since their
delta invariants sum to two, both are cusps.

The generic equation identifies the fibration with a base change of
the family of Simarra Ca\~nate and St\"ohr \cite{SS}. On the affine chart
of that family the equation is
\[
 w^2=b_0+b_1u+b_2u^2+b_3u^3+b_4u^4+u^5+b_6u^6.
\]
On \(B^\circ=B\setminus(\{o\}\cup\{x=0\})\), the substitution \(w=z/x\)
in \eqref{ex:cover} gives the parameter morphism
\[
 (b_0,b_1,b_2,b_3,b_4,b_6)
 =\left(\frac1x,\frac1{x^2},0,\frac{x+1}{x^2},0,
                         \frac{y(x+1)}{x^2}\right).
\]
The two fibrations are therefore birational over \(B^\circ\).
The compactification over \(o\) and the contraction of \(R\) give
\(K_X^2=3<4=2p_g(X)\), proving Theorem~\ref{thm:pencils}\textup{(ii)}.

\end{document}